\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}

\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Real 3SUM on the Additive Real RAM via Prescribed Matrix Entries},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={AI research candidate. Real RAM algorithms for all targets with exact unit-cost addition, subtraction and comparison.},
  pdfkeywords={Real RAM, Real 3SUM, Real-All-Nums-3SUM, All-Numbers 3SUM, prescribed matrix entries, Las Vegas algorithms, Lean}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{lemma}{Lemma}
\newtheorem*{randomized}{Theorem R}
\newtheorem*{deterministic}{Theorem D}
\newtheorem*{singlelist}{Corollary S}
\newtheorem*{prescribed}{Lemma P}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\bits}{\operatorname{bits}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\cost}{\mathcal{L}}

\newcommand{\lo}{\operatorname{lo}}
\newcommand{\hi}{\operatorname{hi}}
\newcommand{\dist}{\mathcal{D}}
\newcommand{\cellset}{\mathcal{G}}
\newcommand{\arm}{\mathcal{T}}
\tikzset{
  axis/.style={draw=slate,line width=.65pt,line cap=round},
  point/.style={circle,draw=ink,fill=ink,inner sep=0pt,minimum size=4.8pt},
  openpoint/.style={circle,draw=rust,fill=white,inner sep=0pt,minimum size=6pt,line width=.85pt},
  guide/.style={draw=slate,densely dashed,line width=.6pt},
  cut/.style={draw=rust,line width=1.25pt},
  extent/.style={draw=sea,line width=1.35pt}
}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Real 3SUM on the Additive Real RAM\\[3pt]
via Prescribed Matrix Entries\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 1
 \enspace$\cdot$\enspace 14 December 2026\par}
\end{center}
\begin{abstract}
We give Real RAM algorithms for Real 3SUM that return a witness for
each attainable target. With exact unit-cost real addition, subtraction
and comparison, a Las Vegas algorithm takes
\(n^{3/2}\exp(O(\sqrt{\log n}))\) expected time on each input and a
deterministic algorithm takes \(n^{5/3}\exp(O(\sqrt{\log n}))\)
worst-case time. We encode prescribed entries of short integer matrix
products using progression-free row codes and a shared sequence of
shifts. The resulting comparison counts support both random pivots and
deterministic cuts at certified gaps. Every doubling is charged, yet a
single real register can accumulate a coefficient of polynomial bit
length. Only control, addresses and integer arithmetic use short words.
The bounds do not extend by this argument to the \(O(\log n)\)-bit
Word RAM or to costs based on coefficient length.
\end{abstract}

\section{Problem and results}\label{sec:results}
Let \(A,B,C\) be three lists of arbitrary real numbers, each of length at
most \(n\). For every original position \(k\) in \(C\), in order, return
\[
 (\mathrm{true},i,j)\quad\text{with}\quad A[i]+B[j]=C[k],
 \qquad\text{or}\qquad
 (\mathrm{false},0,0)\quad\text{if no pair exists}.
\]
Indices start at zero. A witness can be any valid pair. Equal entries
keep their positions. Negative values, zeros and empty lists are allowed.
The decision question asks whether any flag is true.

\step{Model}
On our additive Real RAM, each real register holds an exact real.
Copying a register and each real addition, subtraction and comparison
cost constant time. Control, addresses
and integer arithmetic use \(O(\log(n+2))\)-bit words. The randomized
machine can read successive independent fair bits at unit cost.
Section~\ref{sec:model} specifies the instruction set and its limits.

\begin{randomized}
On this additive Real RAM, a uniform Las Vegas algorithm solves the three-list
problem. It halts
with a correct answer on every bit stream and, for every fixed input, its
expected time is \(n^{3/2}\exp(O(\sqrt{\log n}))\).
\end{randomized}

\begin{deterministic}
On this additive Real RAM, a uniform deterministic algorithm solves the
three-list problem in
\(n^{5/3}\exp(O(\sqrt{\log n}))\) worst-case time.
\end{deterministic}

\begin{singlelist}
On this additive Real RAM both bounds hold for a single list \(X\) of length at
most \(n\). The algorithms report,
at each \(k\), two original indices \(i,j\) with \(X[i]+X[j]+X[k]=0\)
and \(i,j,k\) pairwise distinct, or the same negative answer if impossible.
\end{singlelist}

\newpage
\section[Computation model]{Computation and comparison with earlier bounds}\label{sec:model}
\markright{Computation model}

\subsection{Exact values and short words}
The Real RAM input consists of ordinary lists and a natural number \(n\)
bounding their lengths.
One can take \(n\) to be the largest list length by an initial scan.
A fixed finite program serves every size. Memory has a fixed number of
banks for tags, pointers, short integers and reals. A short address selects a
cell. Short operations include comparison, addition, subtraction, multiplication,
integer quotient and remainder. We allow a fixed constant in the word length
large enough for all intermediate words. Natural subtraction truncates at
zero. On a zero divisor we implement the total conventions \(x/0=0\)
and \(x\bmod 0=x\) by a branch. Even binary long division on these words
would cost only a logarithmic factor.

On real data there is no multiplication, division, floor, bit access or
conversion to an address. To multiply a register by a short signed weight
we double and add, then apply the sign. Each step is charged. The register
itself can hold a multiple \(2^s\delta\) after \(s\) doublings, even when
\(s\) grows polynomially with the input length. Saving time will require
sharing these operations across many outputs.

Write \(\ell(x)=\lfloor\log_2 x\rfloor\) for positive integers and
\(\ell(0)=0\). Define
\[
 \bits(x)=\ell(x)+1,\qquad S(x)=2^{1+\lfloor\sqrt{\ell(x)}\rfloor}.
\]
A factor denoted by \(\cost(n)\) is bounded by \(S(n)^{O(1)}\), with
the constant allowed to vary between occurrences. It absorbs any fixed
power of \(\log(n+2)\). The asymptotic statements use \(n\ge 2\).
Section~\ref{sec:machine} gives finite bounds including smaller sizes.

\subsection{Where the savings arise}
The equation \(a+b=c\) is a standard form of 3SUM~\cite[Section~1]{chan}.
Negating the third list converts it to the zero-sum convention in
\cite[Problems 2.1 and 2.2]{cvx}. Ignoring witness indices gives the
flags of Real-All-Nums-3SUM, also called All-Numbers 3SUM on reals, with
a flag for each copy of a target. Decision trees can use very few
comparisons~\cite[Theorem 1.1]{gp}, \cite[Theorem 1.1]{klm}.
A uniform algorithm also has to find those comparisons and process
their outcomes within its time budget.

We use the ordered blocks and comparison counts of
\cite[Sections 3.3 and 4]{cvx} and \cite[Lemma 36(b)]{aw}.
Alman and Vassilevska Williams give \(O(n^{1.998})\) expected time for
Real 3SUM on a Real RAM with the same real operations~\cite[Theorem 35]{aw}.
On the Real RAM, Chan, Itakura, Ma and Yu give an \(O(n^{1.9998})\)
deterministic algorithm. Their comparisons of input reals use only a pair
sum and a third entry, or sums and differences of two pairs
\cite[Corollary 5.10 and the following paragraph]{cimy}.

Allowing long integer coefficients matters even for addition and
comparison alone~\cite[Appendix A]{cvx}. Fischer, Polak and Schmidt
distinguish comparison-addition from realistic comparison-addition
\cite[Section 1.1]{fps}. The latter charges for the description of
integer coefficients. In Lemma~P even the decoding threshold
can need polynomially many bits. A single \(O(\log n)\)-bit word cannot
in general hold that threshold.

With block length \(d\), we need \(O(n^2/d)\) block queries.
Random selection lets one pair sum vary in each count, generating
\(O(nd)\) records. Deterministic selection lets two vary, generating
\(O(nd^2)\) records. The next lemma processes just the requested counts,
within a factor \(\cost(n)\) of the combined record and query volume.

\newpage
\section{The prescribed entries of a product}\label{sec:product}
\markright{Prescribed entries}
The auxiliary problem uses integer records and real registers.
Let \(u\ge0\) be a public integer
parameter and \(K\) an integer with \(1\le K\le 2^u\). The two input lists consist of records
\[
 (i,\sigma,a,w)\in X,\quad 0\le a<K,
 \qquad
 (\sigma,j,v)\in Y .
\]
Names \(i,\sigma,j\) are nonnegative integers. Weights \(w,v\) are signed
integers. Each list length, name and weight magnitude is at most \(2^u\).
The list \(Q\) has \(q\le 2^u\) requests \((i,j)\) with the same name
bounds, possibly repeated.
Put \(m=|X|+|Y|\). An entry \(X_{i\sigma a}\) or \(Y_{\sigma j}\) is the
sum of the weights of all matching records, zero for an empty sum.

\begin{prescribed}
On the additive Real RAM, given any scale \(\delta>0\), a fixed
deterministic program returns,
in request order and then bucket order, all \(Kq\) integers
\[
   C_{ija}=\sum_\sigma X_{i\sigma a}Y_{\sigma j},
   \qquad (i,j)\in Q,\quad 0\le a<K .
\]
Its worst-case time and space are
\begin{equation}\label{eq:product}
 O\bigl((1+m+Kq\, S(q)^5)(u+1)^2\bigr)
\end{equation}
with \(O(u+1)\)-bit words. In our applications \(u=O(\log(n+2))\).
\end{prescribed}

For \(K=1\) this is an arbitrary list of entries of a sparse matrix
product. There is no term for the size of the rectangle containing the
requested entries. We prove the lemma in three steps.

\subsection{A code for the rows}\label{sec:code}
For \(r\ge1\) put \(s=1+\lfloor\sqrt{\ell(r)}\rfloor\), \(R=2^s=S(r)\)
and \(h=1+\lfloor\ell(r)/s\rfloor\). Then
\(h\le s\) and \(r<R^h\le rR\). Write \(i<r\) in \(h\) base-\(R\)
digits \(x_0,\ldots,x_{h-1}\), including leading zeros. Use the integer
\begin{equation}\label{eq:code}
 \alpha_i=\sum_{\nu=0}^{h-1}x_\nu(2R)^\nu
       +(2R)^h \sum_{\nu=0}^{h-1}x_\nu^2 .
\end{equation}
This variant of Behrend's construction~\cite[p.~331]{behrend} stores the
squared norm above the digit vector. It avoids a search for a populous sphere and permits every vector
to be used.

If \(\alpha_i+\alpha_j=2\alpha_t\), neither side carries out of any
of the low \(h\) digits. Thus the three vectors satisfy \(x+y=2z\)
and \(\|x\|^2+\|y\|^2=2\|z\|^2\). The parallelogram identity gives
\(\|x-y\|^2=0\), hence \(i=j=t\). Finally,
\[
 0\le\alpha_i<(hR^2+1)(2R)^h\le rR^5=:M
\]
because \(h+1\le R\), \(2^h\le R\) and \(R^h\le rR\).
Repeated quotient and remainder, with one running place value and one
sum of squares, compute a code in \(O(u+1)\) steps when \(r\le2^u\).
The integer logarithm and the square root of the logarithm can also
be found in \(O(u+1)\) short steps by doubling and trial increments.

\newpage
\subsection{Placing the requests}\label{sec:placing}
Give each occurrence of \((i,j)\) the slot \(s\) equal to the number
of later requests in row \(i\). In a row of length \(l\) these slots run
from \(l-1\) down to zero. For each power of two \(\Delta\le q\), take
the requests with
\[
   \Delta\le s+1<2\Delta,\qquad b=s+1-\Delta .
\]
In this band, \(0\le b<\Delta\) and a pair \((i,b)\) specifies a unique
request occurrence. A row is active precisely when it has a slot
\(\Delta-1\). Listing those occurrences once gives at most
\(r=\lfloor q/\Delta\rfloor\) rows. Renumber these rows from zero and
use~\eqref{eq:code} with this \(r\). Write \(X_\Delta\) for the left
records in active rows, and \(Q_\Delta\) for this band's requests
with their local slots. In these two lists we use the new row names.
The right list \(Y\) is unchanged.

Set
\[
 B=2^{5u+1},\qquad \beta=2B,\qquad L=2M\Delta K .
\]
Build the real ladder \(t_e=\delta\beta^e\), \(0\le e<L\), by
\(5u+2\) doublings per step. Form three successive tables, with absent
entries understood to be zero,
\begin{align}
 W_j&=\sum_{(i',j,b)\in Q_{\Delta}}t_{(\alpha_{i'}\Delta+b)K},
 & V_\sigma&=\sum_{(\sigma,j,v)\in Y} v W_j,\label{eq:WV}\\
 U_e&=\sum_{\substack{(i,\sigma,a,w)\in X_{\Delta}\\
                 \alpha_i\Delta K+a=e}} w V_\sigma .\label{eq:U}
\end{align}
Here and below a subscript fixed on the left restricts the sum on
the right. In particular the middle sum uses just records with key
\(\sigma\). For each scalar multiple, read the weight magnitude in binary and
apply the sign at the end. The implementation uses \(10u+10\)
binary iterations of constant cost each. It charges the doublings
even on leading zeros.

\step{Shared shifts}
Start with \(Z=0\). For \(e=L-1,\ldots,0\), replace \(Z\) by
\(\beta Z+U_e\). This single descending pass costs \(L(5u+2)\) doublings,
including empty slots. It avoids shifting a separate long register for
every left record. To see which entries it computes, write the final value
as a formal expansion
\[
 Z=\sum_e U_e\beta^e=\delta\sum_{f=0}^{L-1} c_f\beta^f .
\]
A left record \((i,\sigma,a,w)\), a right record \((\sigma,j,v)\), and a
request \((i',j,b)\) contribute \(wv\) to the coefficient at
\begin{equation}\label{eq:cross}
 f=\bigl((\alpha_i+\alpha_{i'})\Delta+b\bigr)K+a .
\end{equation}
The range follows from \(\alpha_i,\alpha_{i'}<M\), \(b<\Delta\) and
\(a<K\). The notation is for the proof. No operation evaluates \(wv\)
by multiplying two real registers.

\step{Isolating a requested entry}
For a request \((t,j_0,b_0)\) read position
\begin{equation}\label{eq:readplace}
       \bigl(2\alpha_t\Delta+b_0\bigr)K+a_0 .
\end{equation}
Equality with~\eqref{eq:cross} first forces \(a=a_0\) and \(b=b_0\)
by the two radices. The code forces \(i=i'=t\). The slot then forces the
request itself, hence \(j=j_0\). Conversely each matching record pair
contributes there exactly once for this occurrence. Thus the coefficient
is \(C_{tj_0a_0}\), even when weights cancel or requests repeat.

\newpage
\subsection{Reading signed coefficients and paying for the shifts}
The formal expansion contains many coefficients we never requested.
We bound \emph{all} of them, since a carry at any one of them could
corrupt the answer. Equation~\eqref{eq:cross} gives
\begin{equation}\label{eq:digitbound}
 |c_f|\le |X|\,|Y|\,q\,(2^u)^2\le 2^{5u}<B .
\end{equation}
We can therefore add \(B\) to every coefficient, making each an ordinary
digit between zero and \(\beta-1\). To do this using only additions,
start with \((T,J)=(\delta,0)\) and repeat \(L\) times
\[
   E\gets B T,\qquad (T,J)\gets(E+E,J+E).
\]
Each first assignment takes \(5u+1\) doublings. Now \(T=\delta\beta^L\)
and \(J=\delta B\sum_{e=0}^{L-1}\beta^e\). Put \(z=Z+J\), so
\(0\le z<T\).

\step{One bit}
Double \(z\). If the result is at least \(T\), emit one and subtract
\(T\). Otherwise emit zero and keep the doubled value. The new residual
lies in \([0,T)\). For the proof, let \(F=(5u+2)L\).
Initially \(z=\delta v\) where \(v\) has the \(F\)-bit expansion of
the biased digits, most significant first. After reading \(j\) bits,
\[
   z=\delta\,2^j\bigl(v\bmod 2^{F-j}\bigr).
\]
The comparison with the fixed threshold \(T=\delta\,2^F\) tests exactly
the next bit, including when the doubled residual equals \(T\).
This proves the invariant by induction. The large integer \(v\) and
its remainder appear only in the analysis. Every \(5u+2\) bits,
finish a short word, subtract \(B\), and prepend the signed result to a
list. At the end this list is in increasing exponent order.

\step{Storage and time}
Use binary tries on short keys. An absent key returns a specified default.
A write can copy the search path, sharing every untouched subtree. Lookup,
addition to a table entry and insertion each take \(O(u+1)\) steps and
at most that many cells. A reverse scan tags requests. Per band, a
constant number of scans produces the row directory with its codes.
Scans of \(X,Y,Q\) and three such dictionaries implement
\eqref{eq:WV}--\eqref{eq:U}. The ladder, the descending pass, biasing,
decoding and indexing the digits use \(O((L+1)(u+1))\) steps.
The crucial length bound is
\[
    L=2\Delta K\,r S(r)^5\le 2Kq\,S(q)^5 .
\]
There are at most \(u+1\) bands. Store each indexed list with its row
directory. A final pass on the original requests uses the saved slots to
identify a band, then~\eqref{eq:readplace} for each bucket. All these
lookups and the output cost \(O((1+Kq)(u+1))\). If \(q=0\), there are
no bands and the output is empty.

All keys, indices, counts and short arithmetic results are bounded by
\(2^{O(u+1)}\) since \(S(r)\le2r\) for \(r\ge1\). This also bounds
the number of cells allocated. Counting every write even when it
supersedes a previous value gives~\eqref{eq:product} for both resources,
proving Lemma~P.\hfill\(\square\)

\step{Why the model matters}
For Lemma~P the pointer implementation in
Section~\ref{sec:machine} bounds ticks and allocated cells by
\[
  11+4q+6|Y|+8|X|+
  300000(1+m+Kq S(q)^5)(u+1)^2 .
\]
The first four terms pay for input. The bound and short magnitudes are
below \(2^{10u+30}\). Yet for \(\delta=1\) the real threshold \(2^F\)
has \(F+1\) bits. Reduction modulo a short prime need not preserve
\(2z\ge T\). This use of order gives no bilinear rank bound over a field.

\newpage
\section{From records to comparison counts}\label{sec:counts}
\markright{Comparison counts}
Here is the precise batching operation used in both algorithms.
It explains how a query can choose its own endpoints and threshold
without causing a scan of a whole block.

\begin{lemma}\label{lem:batch}
Let \(\mathcal A,\mathcal B,\mathcal Q\) be lists of records of
combined length \(V\le(n+2)^{O(1)}\). A local field is a short integer
or Boolean computed from one record, public parameters and shared
indexed tables. Let \(F(x,y,q)\) be a fixed Boolean combination of local
Booleans and order or equality tests between fields. Assume uniform
\(\polylog(n+2)\) time per record to compute all local fields. Given a
positive scale, the additive Real RAM computes
\[
    \sum_{x\in\mathcal A}\sum_{y\in\mathcal B}
             \ind\{F(x,y,q)\} \qquad(q\in\mathcal Q)
\]
in \((1+V)\cost(n)\) time. The bound also permits short local integer
weights and summation over a fixed number of indices, each ranging over
a common list enumerable in \(\polylog(n+2)\) time from public
parameters or table sizes. The same local cost limit applies to all
fields and weights for each index tuple. The shared tables are built
separately.
\end{lemma}

\begin{proof}
First let the three records emit, respectively,
\((i,\sigma,w)\), \((j,\tau,v)\) and \((i',j',z)\).
An elementary contribution is
\[
 wvz\,\ind\{i=i'\}\,\ind\{j=j'\}\,\ind\{\sigma=\tau\}.
\]
Apply Lemma~P with \(K=1\), putting the right fields in key-column
order. Multiply each short returned integer by its own \(z\). Unused
names can be zero and unused weights one. Thus any equality between
two roles has a place. A local predicate just gives a zero or one weight.

Two elementary contributions multiply pointwise by pairing corresponding
names and multiplying the weights on each record. The map
\((a,b)\mapsto(a+b)^2+a\) on nonnegative integers is injective because
the intervals for consecutive sums are disjoint. A fixed number of such
pairings keeps the fields short. Products are taken \emph{before} the sum
over \(x,y\). For complements and unions use \(1-f\) and \(f+g-fg\)
on indicators and expand by distributivity.

For two nonnegative fields \(a,b<2^p\), the indicator of \(a<b\)
is the sum over \(0\le j<p\) of
\begin{equation}\label{eq:bit}
 \ind\{\lfloor a/2^{j+1}\rfloor=\lfloor b/2^{j+1}\rfloor\}
 \,\ind\{a_j=0\}\,\ind\{b_j=1\}.
\end{equation}
Here \(a_j,b_j\) are bits of short words, counted from the low end.
Only the highest differing bit can contribute. Signed fields can first
be translated by a public bound. The equality links two records and
the other two factors are local. We can use the chosen level in other
local fields of the same term.

The expansion has only polylogarithmically many terms, since the
number of tests is fixed and the level indices form a fixed-dimensional
product. Per term, construct the three lists by scans and use one call of
Lemma~P. Intermediate signed counts are polynomially bounded by the
list lengths, weights and number of terms. Summing in query order proves
the bound, including the cost of making those lists.
\end{proof}

\newpage
\section{A staircase of blocks}\label{sec:blocks}
\markright{A staircase of blocks}
Label each entry by its original position. If either factor list is empty,
all answers are negative. Otherwise make a zero real by subtraction and
form \(\delta=\sum_i|A[i]|+\sum_j|B[j]|\). If this vanishes, the first
pair witnesses precisely the zero targets. In all remaining cases we have
the positive scale for Lemma~P. This preparation works also for an empty
target list.

Use integer parameters
\begin{equation}\label{eq:sizes}
 k_0=1+\lfloor\ell(n)/6\rfloor,\qquad
 N=2^{6k_0},\qquad H=6k_0+1 .
\end{equation}
Thus \(n<N\le64(n+1)\). Sort both factor lists by real value, retaining
the labels. Read every position beyond the end up to length \(N\) as
the last entry, including its label. Divide each padded array into
\(m=N/d\) blocks of \(d\) entries. Henceforth \(m\) counts blocks per side. We take \(d=2^{3k_0}\) for Theorem~R and
\(d=2^{2k_0}\) for Theorem~D. In both cases \(d^2<2^H\).

For a cell \((i,j)\) of two blocks write \(A_i[p]\), \(B_j[q]\) for the
two sorted values and use the point set
\[
 \cellset=\{0,\ldots,d-1\}^2,\qquad
 v(p,q)=A_i[p]+B_j[q].
\]
We count positions, including all ties. We never store a table of the
\(d^2\) values for each queried cell.

\begin{lemma}\label{lem:stair}
For each target \(c\) one can generate \(2m\) cells, with repetition,
such that if \(c\) is attainable then some generated cell contains a
witness. Only \(O(m)\) array probes and arithmetic operations are needed.
\end{lemma}
\begin{proof}
Start at \(i=0,\ j=m\). While \(i<m\) and \(j>0\), retain
\((i,j-1)\) and compare \(A_i[d-1]+B_{j-1}[0]\) with \(c\).
If the corner is smaller, every entry in the current row of blocks
strictly to the left of this cell is too small, so increment \(i\).
Otherwise decrement \(j\). If the corner is strictly larger, all entries
in the remaining rows of that column are too large.
Equality already gives a witness in the retained cell. This preserves a witness in the retained cells or the remaining
rectangle whenever one exists. The nonnegative potential \(m-i+j\)
drops by one. Pad the list with \((0,0)\) after the scan finishes.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.80cm,y=.48cm,font=\small]
  \foreach \k in {0,8.15}{
    \begin{scope}[xshift=\k cm]
      \draw[axis,xstep=.80cm,ystep=.48cm] (0,0) grid (5,4);
      \fill[ink!12] (4,3) rectangle (5,4);
      \draw[ink,line width=.95pt] (4,3) rectangle (5,4);
      \node[point] at (4.21,3.30) {};
    \end{scope}
  }
  \foreach \x in {.5,1.5,2.5,3.5}{\node[sea] at (\x,3.5) {\(<c\)};}
  \node[anchor=east,ink] at (-.10,3.5) {\(i\)};
  \draw[extent,-{Stealth[length=5pt]}] (5.24,3.6)--(5.24,2.4);
  \node[sea] at (2.38,4.60) {advance one row};
  \begin{scope}[xshift=8.15cm]
    \foreach \y in {.5,1.5,2.5}{\node[rust] at (4.5,\y) {\(>c\)};}
    \node[anchor=east,ink] at (-.10,3.5) {\(i\)};
    \draw[cut,-{Stealth[length=5pt]}] (4.65,4.49)--(3.65,4.49);
    \node[rust] at (1.51,4.60) {drop a column};
  \end{scope}
\end{tikzpicture}
\caption{The remaining block rectangle, with increasing indices down and
to the right. Keep the shaded cell before moving. Its lower left corner
is below \(c\) on the left and above \(c\) on the right.}\label{fig:stair}
\end{figure}

There are \(Q=2m|C|\) requests, each carrying a cell, a target and its
original label. For each, test the bottom and top points \((0,0)\) and
\((d-1,d-1)\). On a hit set both endpoints to the hitting point.
Otherwise use their respective values as lower and upper bounds \(L,U\).
Keep the open window
\begin{equation}\label{eq:window}
   G=\{x\in\cellset:L<v(x)<U\},\qquad P=|G|.
\end{equation}
Each attainable target in the cell has a saved witness or one in \(G\).
A hit freezes the window with \(P=0\). Pivoting at a point of \(G\)
maintains this invariant by testing equality, then raising \(L\) or
lowering \(U\) on a miss. This discards all copies of a missed value.

\newpage
\section[Counting and selection]{Counting and selecting inside a window}\label{sec:select}
\markright{Counting and selection}
We explain how to handle different cells, endpoints and search positions
in a common batch. Let an \emph{anchor} \(e=(p_0,q_0)\) be an actual
position, retained with its cell. Initially all endpoints are anchors.
Within each block form the ordered differences of every pair of entries.
Both sides together give \(2md^2=2Nd\) numbers. Sort them into a single
indexed list \(D\). Define \(\lo_D(z)\) and \(\hi_D(z)\) as the numbers
of entries strictly below and at most \(z\), respectively. On the entries
of \(D\), lower ranks preserve strict order and equality even with ties.
For \(a\in D\) and arbitrary \(b\), \(a\le b\) is equivalent to
\(\lo_D(a)<\hi_D(b)\).

\step{One free point}
For \(x=(p,q)\) the comparison
\begin{equation}\label{eq:fred}
  v(x)<v(e)\quad\Longleftrightarrow\quad
    A_i[p]-A_i[p_0]<B_j[q_0]-B_j[q]
\end{equation}
is the difference comparison commonly called Fredman's
trick~\cite{fredman}, \cite[Section 1.5]{gp}. Precompute records as in the first row
of Table~\ref{tab:one}. Fields from either side can look up their own
difference rank. A query fixes just the block and anchor coordinate on
each side. Those two equalities leave exactly one record pair for every
\(x\in\cellset\). Lemma~\ref{lem:batch} now tests~\eqref{eq:fred}.
Weak comparisons follow by complementing the opposite strict comparison.

\begin{table}[ht]
\centering\small
\caption{Records for one cell query. Each list is shared by all requests.
The last two coordinates of each record in the second row give the
free points \(x=(p,q)\) and \(y=(p',q')\).}\label{tab:one}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Summation & Left record & Right record & Records per side\\
\midrule
One point & \((i,p_0,p)\) & \((j,q_0,q)\) & \(md^2=Nd\)\\
Ordered pair & \((i,p_0,p,p')\) & \((j,q_0,q,q')\) & \(md^3=Nd^2\)\\
\bottomrule
\end{tabular*}
\end{table}

\step{Position prefixes}
Let \(\ord(p,q)=pd+q\) and \(E_s=\{x:\ord(x)<s\}\) for
\(0\le s\le d^2\). Its test is \(p<\lfloor s/d\rfloor\), or
\(p=\lfloor s/d\rfloor\) and \(q<s\bmod d\).
The request supplies the quotient and remainder. Hence
\begin{equation}\label{eq:prefix}
 P_s=|G\cap E_s|=
 \max\left(0,\sum_{x\in E_s}\ind\{v(x)<U\}
                    -\sum_{x\in E_s}\ind\{v(x)\le L\}\right).
\end{equation}
When \(L<U\), the second count discards just the positions in the first
whose values are at most \(L\). When \(L\ge U\), the signed difference
is nonpositive and the window is empty. The subtraction is performed
on the returned counts. In particular, a left record need not encode
both the lower and upper anchor coordinates.
A batch of \(Q\) such requests costs \((1+Nd+Q)\cost(n)\),
including sorting and indexing \(D\).

\step{Selection}
For any \(0\le j<P=P_{d^2}\), find adjacent prefix lengths \(s,s+1\)
with \(P_s\le j<P_{s+1}\). Then the position with ordinal \(s\)
is the requested point. A bisection on prefix lengths takes at most
\(H\) steps. At every step use one batch for all windows, with one
current prefix length per request. The displayed batch bound still holds
after absorbing this logarithmic factor. This chooses ranks in position
order, so coincident sums need no perturbation.

For instance, take the blocks \((1,1,3,3)\) and \((0,2,2,2)\)
and endpoints of values \(1,5\). The eight surviving ordinals are
\(1,2,3,5,6,7,8,12\), all at value \(3\). Rank three selects ordinal
five. A miss at that value removes all eight positions. The two counts in
\eqref{eq:prefix} implement this convention without listing the ties.

\newpage
\section{The Las Vegas search}\label{sec:random}
\markright{The Las Vegas search}
At the start read \(64H\) words of \(H\) independent fair bits each.
Use them in reverse list order, one word per synchronous round.
The same word serves every window in a round. Each update reads
just this word and the current states. Hence the next word is uniform
conditional on the outcomes of all earlier rounds of this search.

\step{One round}
For a window with \(P>0\) reduce the short word \(z\) modulo
\(M_P=2^{\bits(P)}\). If the residue is at least \(P\), leave the window
unchanged. Otherwise select the point at that zero-based rank by
Section~\ref{sec:select} and pivot there. Empty windows stay fixed.
Since \(P<M_P\le2P\) and \(M_P\) divides \(2^H\), each residue has
exactly \(2^H/M_P\) preimages. Acceptance has probability at least
\(1/2\), including at powers of two, and the accepted position is
uniform on \(G\).

\begin{lemma}\label{lem:contraction}
Conditional on the previous rounds, the expected new mass of a window
is at most \(7P/8\).
\end{lemma}
\begin{proof}
For \(a,b\in G\), let \(K(a,b)\) indicate that \(b\) survives a pivot at
\(a\). This requires either \(v(a)<c\) and \(v(a)<v(b)\), or \(c<v(a)\)
and \(v(b)<v(a)\). Both \(K(a,b)\) and \(K(b,a)\) can be one only
when the two values are strictly on opposite sides of \(c\). Let
\(l,r\) count positions strictly below and strictly above \(c\).
Summing this observation over ordered pairs gives
\[
 2\sum_{a,b\in G} K(a,b)\le P^2+2lr\le\tfrac32 P^2 .
\]
The mean over accepted pivots is at most \(3P/4\) for \(P>0\).
A rejection preserves the mass, giving the stated factor.
The empty case has mass zero throughout.
\end{proof}

\step{A fixed stopping rule}
Let \(\Phi\) be the sum of the masses of all requests.
Linearity of conditional expectation suffices even though the pivots
are correlated. With \(R_0=64H\) and \((7/8)^8\le1/2\),
\[
 \EE\Phi_{R_0}\le 2^{-8H}\Phi_0,\qquad \Phi_0\le Qd^2 .
\]
Count once more. If any request still has positive mass, run \(d^2\)
further synchronous rounds, each with word zero. Each nonempty window
then loses at least one position per round. Thus every bit stream leads
to termination and the invariant of Section~\ref{sec:blocks} gives
correctness. The number \(J\) of further rounds is
\(d^2\ind\{\Phi_{R_0}>0\}\). As \(\Phi_{R_0}\) is a nonnegative
integer,
\[
   \EE J\le d^2\EE\Phi_{R_0}\le Qd^4\,2^{-8H}\le1 ,
\]
using \(Q\le2N^2\), \(d^2=N\) and \(N<2^H\).

\step{Early returns}
For a uniform upper bound define \(\bar J\) by the mathematical search
on every input, using zero values on an empty side of the grid.
When the search runs, \(\bar J=J\). When Section~\ref{sec:blocks}
returns early, no further rounds run, although \(\bar J\) can be
positive. The same estimate \(\EE\bar J\le1\) holds because the
contraction proof needs only the grid values, the window sizes and
the word distribution. This is an accounting device. There is no
product call on a zero scale.

\step{Real RAM time}
With \(d=m=2^{3k_0}\), preprocessing, a full round and the final test
each cost at most \((1+Nd+Q)\cost(n)\). Even if all windows are
updated in every extra round, the mean charge for those rounds fits
the same bound. Since \(Nd=Nm=2^{9k_0}=N^{3/2}\), the expected total is
\(n^{3/2}\cost(n)\). We account for output and the bit source in
Sections~\ref{sec:output} and~\ref{sec:machine}.

\newpage
\section[Distance tests]{A distance with separate left and right tests}\label{sec:distance}
\markright{Distance tests}
A deterministic pivot should discard a fixed fraction of the positions
even if the target is very near one end. We will first find a position
with many nearby neighbors. An arbitrary threshold on a difference of
pair sums would couple both sides of a record with a third real from the
query. We replace that difference by a value from a small common list.

\subsection{A cut in the sorted differences}
In a fixed cell take \(x=(p,q)\), \(y=(p',q')\) with \(v(x)<v(y)\).
As in~\eqref{eq:fred}, set
\[
   X=A_i[p]-A_i[p'],\qquad Y=B_j[q']-B_j[q].
\]
Thus \(X<Y\) and \(Y-X=v(y)-v(x)\). Use the lower ranks
\(a=\lo_D(X)\), \(b=\lo_D(Y)\). At their highest differing bit \(j_0\)
they have a common prefix
\(r=\lfloor a/2^{j_0+1}\rfloor=\lfloor b/2^{j_0+1}\rfloor\).
The last index of the lower half of this prefix class is
\(s=(2r+1)2^{j_0}-1\). Then \(a\le s<b\). With \(z=D[s]\) we have
\(X\le z<Y\), since \(b\) is the first occurrence of \(Y\).
Define
\begin{equation}\label{eq:distance}
 \dist(x,y)=\max\{z-X,Y-z\}.
\end{equation}
Interchange the points for the opposite order and set \(\dist=0\)
on equal values. This is symmetric and satisfies
\begin{equation}\label{eq:sandwich}
 0\le\dist(x,y)\le |v(x)-v(y)|\le 2\dist(x,y).
\end{equation}
The two nonnegative lengths in Figure~\ref{fig:arms} sum to the
true difference. No triangle inequality is needed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[axis] (0,0)--(12,0);
 \draw[extent] (1,0)--(4.7,0);
 \draw[cut,densely dashed] (4.7,0)--(11,0);
 \foreach \x/\lab in {1/X,4.7/z,11/Y}{
   \node[point] at (\x,0) {};
   \node[below=3pt] at (\x,0) {\(\lab\)};
 }
 \draw[axis,{Stealth[length=4pt]}-{Stealth[length=4pt]}] (1,.40)--node[above,sea] {\(z-X\)}(4.7,.40);
 \draw[axis,{Stealth[length=4pt]}-{Stealth[length=4pt]}] (4.7,.40)--node[above,rust] {\(Y-z\)}(11,.40);
\end{tikzpicture}
\caption{The shared prefix determines the same cut on both sides.
The longer segment gives \(\dist\). Each side computes only its own
segment length and compares its lower rank with the upper rank of the
query threshold.}
\label{fig:arms}
\end{figure}

\subsection{All possible scales}
Use a common bit width \(b_D=O(\log(n+2))\) with \(|D|<2^{b_D}\).
For every entry \(Z\) in \(D\) and every \(0\le j<b_D\), compute
\[
 s_j(Z)=\bigl(2\lfloor\lo_D(Z)/2^{j+1}\rfloor+1\bigr)2^j-1,
 \qquad a_j(Z)=|Z-D[s_j(Z)]|.
\]
Use zero as the array value for an out-of-range slot. It never occurs
at the separating bit of a valid pair. Sort all the \(a_j(Z)\) together
with zero into \(\arm\). This costs \(O((1+Nd)\polylog(n+2))\)
time and space. Every positive distance occurs in \(\arm\), since the
maximum in~\eqref{eq:distance} is one of its two arguments. Ties
contribute the explicitly included zero.

\newpage
\subsection{Ordered pairs in a window}
\markright{Counting close pairs}
For a nonnegative threshold \(t\) supplied by a request, the test
\(\dist(x,y)\le t\) expands as follows. Include equality of values, and
for each strict direction sum over separating bits. In the \(X<Y\)
direction combine the three tests of~\eqref{eq:bit} with
\[
 \lo_{\arm}(a_j(X))<\hi_{\arm}(t),\qquad
 \lo_{\arm}(a_j(Y))<\hi_{\arm}(t).
\]
The cut test uses just the two records. The two extra comparisons
link one record each to the request. Even for different thresholds in
every request, the left and right lists do not depend on those thresholds. Each rank is computed by binary
search in an indexed table. Exactly the separating term contributes for
an eligible unequal pair. The same method works when one point is an
anchor. It also tests a specified direction alone.

We maintain a representation of an endpoint \(E\) by one anchor and a
constant amount of additional data. It must give both indicators
\(\ind\{v(x)<E\}\) and \(\ind\{v(x)\le E\}\) by the preceding tests
for every position in the cell. An actual anchor qualifies by
\eqref{eq:fred}. Section~\ref{sec:gap} constructs the only other kind we
will need.

\begin{lemma}\label{lem:close}
For a nonempty window with such endpoints and \(t\ge0\) satisfying
\(2t<U-L\), put
\[
 F_s(t)=\#\{(x,y)\in G^2:x\in E_s,\ \dist(x,y)\le t\},\qquad
 F(t)=F_{d^2}(t).
\]
These are counts of ordered pairs, including self-pairs. A batch of
\(Q\) requests with their own cells, windows, prefix lengths and
thresholds costs \((1+Nd^2+Q)\cost(n)\).
\end{lemma}
\begin{proof}
For a pair with \(\dist(x,y)\le t\), its values differ by at most \(2t\).
If either is at most \(L\), both are strictly below \(U\). Thus on such
pairs the indicator of membership in \(G^2\) equals
\begin{equation}\label{eq:two}
  \ind\{v(x)<U,\ v(y)<U\}
  -\ind\{v(x)\le L\ \text{or}\ v(y)\le L\}.
\end{equation}
Multiply both terms by the proximity and prefix indicators and sum over
the entire cell. For each term, match the relevant endpoint's two
anchor coordinates as in Section~\ref{sec:select}. Each side now has
two free coordinates, as in Table~\ref{tab:one}. The pair of records
\((i,p_0,p,p')\), \((j,q_0,q,q')\) gives the unique ordered pair
\(((p,q),(p',q'))\) at that anchor. Lemma~\ref{lem:batch} applies to
each term with \(Nd^2\) records on each side. The subtraction removes
the need to index the records by two anchors at once. In particular it
avoids the extra factor of \(d\) per list that a second independent
anchor would cost.
\end{proof}

\step{Bisection without monotonicity}
We shall use the following search repeatedly. Given tests \(f(0)\)
true and \(f(b)\) false, keep a true left endpoint and a false right
endpoint. Test an interior midpoint and replace the endpoint having
its truth value. In \(O(\log(b+1))\) steps we have \(f(j)\) true
and \(f(j+1)\) false. Even a nonmonotone sequence has such a crossing.
All searches on polynomial ranges can be synchronized by padding
finished searches with in-range probes.

\newpage
\section{Choosing a scale and a point}\label{sec:density}
\markright{Choosing a scale}
Fix a nonempty window and put \(W=U-L>0\), \(b=65536=256^2\).
We need a scale with many close pairs, yet few pairs at every strictly
smaller distance. A large tie class can make the distinction essential.

\begin{lemma}\label{lem:scale}
One can find \(t\in\arm\) satisfying
\begin{align}
 128t&\le W,\label{eq:guard}\\
 b\,\#\{(x,y)\in G^2:\dist(x,y)<t\}&<P^2\le bF(t).\label{eq:jump}
\end{align}
If \(t>0\), any closed interval of length at most \(16t\)
contains values of fewer than \(P/8\) positions of \(G\).
\end{lemma}
\begin{proof}
Let \(t_0,\ldots,t_{a-1}\) be the sorted list \(\arm\), with repeats.
Take \(f(0)\) true and, for \(0\le j<a\), use the test
\[
 f(j+1)=[128t_j\le W]\ \land\ [bF(t_j)<P^2].
\]
When the first condition fails, the signed expression obtained
from~\eqref{eq:two} may be computed and ignored. It is never
interpreted as a pair count in that case. Otherwise
\(2t_j<W\), so Lemma~\ref{lem:close} applies. The final test is false
because the largest entry covers every distance. Find an adjacent
true-to-false crossing \(j,j+1\) and take \(t=t_j\).
All distances strictly smaller than \(t\) occur no later than \(j-1\).
For \(j>0\), the true test \(f(j)\) bounds all such pairs by
\(F(t_{j-1})<P^2/b\). This gives the strict inequality of~\eqref{eq:jump}.
For \(j=0\) there are no such distances.

For \(t>0\), a closed interval of length less than \(t\) containing
\(k\) positions of the window supplies \(k^2\) ordered pairs of distance
less than \(t\), by~\eqref{eq:sandwich}. Thus \(256k<P\). By halving
an interval of length less than \(2^i t\) into \(2^i\) closed pieces
of length less than \(t\), its count is less than \(2^iP/256\).
Overlaps at the endpoints can only increase the sum. These subdivisions
are for the proof alone.

If \(128t>W\), apply this estimate with \(i=7\) to \([L,U]\).
It would contain fewer than \(P/2\) positions of \(G\), a contradiction.
This proves~\eqref{eq:guard}, also immediate at \(t=0\).
The false test at \(j+1\) now implies \(P^2\le bF(t)\).
For positive \(t\), taking \(i=5\) proves the final assertion.
\end{proof}

\subsection{Finding a point of large degree}
Write \(h_t(x)=\#\{y\in G:\dist(x,y)\le t\}\). We want an actual
\(x\in G\) with \(b h_t(x)\ge P\). Search the ordinal prefixes for a
true-to-false crossing of
\begin{equation}\label{eq:degree}
    bF_s(t)\le (P-1)P_s .
\end{equation}
The empty prefix gives equality. At \(s=d^2\) the left side is at least
\(P^2\), strictly greater than \((P-1)P\). At a crossing the new position
\(x\) must lie in \(G\), since otherwise neither side changes.
The prefix mass increases by one, and the first-coordinate restriction
in \(F_s\) adds exactly \(h_t(x)\) ordered pairs. Subtracting the two
inequalities gives \(b h_t(x)>P-1\), as required by integrality. Both searches need only logarithmically many synchronized
batches. No list of the neighbors of \(x\) is constructed.

\newpage
\section{Splitting at a point or a gap}\label{sec:gap}
\markright{Points and gaps}
For a nonempty window let \(a=4b=262144\) with \(b\) as in
Section~\ref{sec:density}. Call a real cut \(z\) \emph{balanced} if both its strict tails in
\(G\) have size at most \(P-P/a\). This implies \(L<z<U\).
We will give a balanced cut whose two prefix tests still need only
one anchor each.

\subsection{Moving away from a crowded end}
Let \(x\) be the point from~\eqref{eq:degree} and put \(\xi=v(x)\).
Count the strict tails of \(\xi\) using~\eqref{eq:prefix} on
\((L,\xi)\) and \((\xi,U)\). For a tail of size \(s\), its being too
large is the short test \(a(P-s)<P\). If neither is too large, choose
the actual anchor \(x\). This always suffices when \(t=0\), since the
entire neighborhood of size at least \(P/b\) then has value \(\xi\).

Suppose the right tail is too large. We have \(t>0\).
For every \(z\) with \(\xi+2t\le z\le\xi+16t\), all \(h_t(x)\)
neighbors are at or below \(z\) by~\eqref{eq:sandwich}. The strict
right tail of \(z\) therefore has size at most \(P-P/b\). Fewer
than \(P/a\) positions are at or below \(\xi\), and fewer than \(P/8\)
are in \([\xi,\xi+16t]\) by Lemma~\ref{lem:scale}. Thus the strict
left tail of \(z\) has size less than \(P/a+P/8\le P-P/a\).
Every such cut is balanced. Negating the values in this argument
gives the interval \([\xi-16t,\xi-2t]\) for a large left tail.

\step{Search the entire cell}
In the rightward case seek an actual position \(y\in\cellset\) with
\begin{equation}\label{eq:bridge}
   \xi<v(y),\qquad 2t<\dist(x,y)\le8t .
\end{equation}
For each prefix \(E_s\) the number of such points is
\[
 \sum_{y\in E_s}\ind\{\xi<v(y)\}
   \bigl(\ind\{\dist(x,y)\le8t\}-\ind\{\dist(x,y)\le2t\}\bigr).
\]
Here \(x\) is fixed. One free point suffices in Table~\ref{tab:one}.
Both proximity tests use the direction shown, with thresholds supplied
by the request. Call the count \(B_s\). If \(B_{d^2}=0\), return the sentinel
\(d^2\). Otherwise select the point of ordinal \(s\) with
\(B_s=0<B_{s+1}\).
This search costs \((1+Nd+Q)\cost(n)\) for all requests.

If a position \(y\) is found, then \(2t<v(y)-\xi\le16t\)
by~\eqref{eq:sandwich}, so choose \(y\). Its balanced value lies
inside \((L,U)\) even though the search covered the entire cell.
If none exists, choose the \emph{virtual} cut \(z=\xi+6t\)
shown in Figure~\ref{fig:gap}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.75cm,y=.85cm,font=\small]
 \draw[axis,-{Stealth[length=5pt]}] (-.65,0)--(16.95,0);
 \draw[extent] (2,.96)--(16,.96);
 \draw[extent] (2,.88)--(2,1.04) (16,.88)--(16,1.04);
 \node[sea,above] at (9,.98) {every cut is balanced};
 \draw[cut,densely dashed] (4,.39)--(8,.39);
 \draw[cut] (4,.29)--(4,.49) (8,.29)--(8,.49);
 \draw[guide] (4,.29)--(4,0) (8,.29)--(8,0);
 \foreach \x in {2,4,6,8,16}{
    \draw[axis] (\x,.09)--(\x,-.09);
    \node[below=3pt] at (\x,0) {\(\x t\)};
 }
 \node[point] at (0,0) {};
 \node[below=3pt] at (0,0) {\(0\)};
 \node[openpoint] at (6,0) {};
 \draw[cut] (6,.10)--(6,.62);
 \node[anchor=west,rust] at (8.4,.39) {gap if the search fails};
\end{tikzpicture}
\caption{Offsets from \(\xi\) toward a large right tail.
A point at offset in \((4t,8t]\) would satisfy~\eqref{eq:bridge}.
A failed search thus certifies the open circle at offset \(6t\)
against the entire cell.}
\label{fig:gap}
\end{figure}

The leftward search uses \(v(y)<\xi\) and the same distance conditions,
with fallback \(z=\xi-6t\). All comparisons with multiples of \(t\)
use a fixed number of additions and subtractions.

\newpage
\subsection{Using a virtual cut in the next round}
\markright{Virtual cuts}
Write \(R_t(x,y)=\ind\{v(x)<v(y),\ \dist(x,y)\le t\}\).
The search of~\eqref{eq:bridge} used \(R_{8t}-R_{2t}\). If the
rightward search fails, then for every \(y\) of value above \(\xi\)
either \(\dist(x,y)\le2t\) or \(\dist(x,y)>8t\).
In the first case the increment is at most \(4t\). In the second it
exceeds \(8t\). No point in the cell has value \(\xi+6t\).
Consequently \emph{both} the strict and the weak prefix tests at this
virtual cut are given by
\begin{equation}\label{eq:plus}
  \ind\{v(y)\le\xi\}+R_{8t}(x,y).
\end{equation}
For a failed leftward search there is no point at \(\xi-6t\), and both
tests there equal
\begin{equation}\label{eq:minus}
  \ind\{v(y)<\xi\}-R_{8t}(y,x).
\end{equation}
Indeed this subtracts precisely the points to the left of \(\xi\)
within distance \(2t\), whose values are at least \(\xi-4t\).

These identities explain the domain of the search. The two terms of
\eqref{eq:two} count over the whole cell prior to subtraction. Certifying
a gap only among the surviving positions would leave those terms
unjustified. Store a virtual endpoint as \((x,\text{direction},t)\)
with a flag. Its tests refer to the actual point \(x\) and never to an
earlier endpoint. Hence the number of tests per count stays bounded
independently of the number of rounds.

\subsection{Updating the window and proving Theorem D}
Compare the balanced cut with \(c\). If it is smaller, make it the lower
endpoint. If larger, make it the upper endpoint. Equality at an actual
point saves that point in both endpoints. Equality at a virtual cut
implies that the cell has no solution, so retain the lower part.
No virtual cut is ever used as a witness. Empty windows keep their
state. Where a synchronized computation needs a position for an inactive
request, it uses an in-range position and discards the proposed update.

In either strict comparison branch the survivors constitute a strict
tail of the chosen cut. The virtual equality branch has the same
property, and an actual equality leaves no open window. Every active
transition therefore replaces \(P\) by \(P'\le P\) with
\(a(P-P')\ge P\). Thus \(a\) consecutive rounds at least halve the
mass. Indeed, if the final mass is \(P_*\), summing the losses gives
\(a(P_{\rm start}-P_*)\ge aP_*\). Since \(d^2<2^H\), exactly
\(aH\) scheduled rounds suffice to empty every window. A solved request
still has its actual witness. An attainable target could not have lost
its last witness by the open-window invariant.

The two catalogs and the record lists are built in
\((1+Nd^2)\cost(n)\) time. Each round uses the two searches of
Section~\ref{sec:density}, the two tail counts and the search for
\eqref{eq:bridge}, costing \((1+Nd^2+Q)\cost(n)\) in total.
All comparison thresholds and query-dependent data are computed anew
by short operations and exact real additions, subtractions and comparisons.
With \(d=2^{2k_0}\) and \(m=2^{4k_0}\),
\[
 Nd^2=Nm=2^{10k_0}=N^{5/3}.
\]
The scheduled \(aH=O(\log(n+2))\) rounds thus cost
\(n^{5/3}\cost(n)\) worst-case time on the additive Real RAM.
The final steps are common to the two algorithms.

\newpage
\section[Original witnesses]{Original witnesses and distinct indices}\label{sec:output}
\markright{Original witnesses}

\step{Returning to the inputs}
For each retained cell test the actual point stored with its lower
endpoint against the target. Even when the endpoint is virtual, a positive
answer requires equality at the underlying actual point.
On equality, read the two original indices from the labeled arrays.
Every pair so returned is sound, including after padding. If a target is
attainable, Lemma~\ref{lem:stair} supplied a cell containing a witness.
The invariant and termination ensure a stored hit there. In the zero-scale
branch the first pair already has its original labels.

Store positive reports in a trie under the original target position,
allowing a new positive report to replace an earlier one. A scan of
the target indices returns the stored answers, with
\((\mathrm{false},0,0)\) for missing keys. Distinct occurrences of equal
targets have distinct keys. On a nontrivial three-list instance this
takes \(O((1+Q+n)\polylog(n+2))\) time and space. This proves the
required output guarantee for Theorems R and D.

\subsection{One list with three distinct positions}
Give every original position in \(X\) its \(H\)-bit index.
For each ordered pair of bit positions, color each index by the two
bits there. For every ordered triple of distinct colors from the four
possibilities, make three labeled lists in that order, negating each
value of the third list. Run the three-list procedure on each split, keeping the original labels.
Aggregate the positive reports by the original third position across all
runs and output in order. Include direct hits from the \(\delta=0\)
branch. For example, on three zeros it is the first pair from two
\emph{different} color classes that witnesses the remaining zero.

Distinct colors enforce distinct indices. Conversely, take any three
distinct indices \(i,j,k\). Some bit separates \(i,j\). Index \(k\)
agrees at that bit with exactly one of them. Choose a second bit that
separates \(k\) from that one. The colors are now all different and
the appropriate ordered triple is tried. A zero sum therefore supplies a
positive report for the designated \(k\). This proof applies without
any condition on equality of values.

The number of splits is \(24H^2\). Each requires a scan of the original
list and creates at most \(2Nm\) reports in a nontrivial run. The
aggregate time outside the searches fits the same bounds as above,
up to powers of \(\log(n+2)\). In the randomized program use the same
bit tape for every split. The input of each split is determined by
the original list and its colors alone. Its marginal expectation is
therefore bounded by Section~\ref{sec:random}, and the expectations
add without any independence assumption between splits. Each split is
correct on every tape. This proves Corollary~S.

\step{Real RAM costs}
The following charges include all active and inactive records. Each
column permits a common factor \(\cost(n)\). The random column gives the
expected charge for the whole search, including its final rounds.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Source of work & Las Vegas & Deterministic\\
\midrule
Labels, sorting, differences and scales & \(N+Nd\) & \(N+Nd\)\\
Cells, queries and returning witnesses & \(N+Nm\) & \(N+Nm\)\\
Summation records and prescribed products & \(Nd+Nm\) & \(Nd^2+Nm\)\\
\midrule
Balanced volume & \(2^{9k_0}\) & \(2^{10k_0}\)\\
\bottomrule
\end{tabular*}
\end{center}

\newpage
\section[Machine and costs]{From the algorithms to a uniform machine}\label{sec:machine}
\markright{Machine and costs}
We describe how the running times cover the programs that return the
answers. The accompanying Lean development separates a budget for a
finite program from the cost of its execution on a store.

\subsection{A costed instruction set}
A scalar cell holds a tag and a short integer, a Boolean or an exact real.
A link cell holds one or two earlier addresses. A distinguished tag marks
the empty list or tree. Starting with empty memory, write the input as
tagged cells, with links to components already stored. This costs one
tick per cell. The ordinary three-list input occupies at most \(5+6n\)
cells before the size information. A list of reals uses one cell for
each value, one link per element and a terminal cell.

The program syntax contains word and real gates, projections, constructors,
branches, composition, list scans and counted loops. Each elementary operation in a gate uses available pointers. It reads
a bounded number of cells and can append a new cell or retain a
pointer. Each real arithmetic gate is
addition or subtraction. Real comparison is strict order, so equality
uses two order tests. Selecting one branch costs its guard, the chosen
branch and constant control. Keeping a pair of results links two
pointers. No copied pointer causes its reachable list to be traversed.

A scan carries an environment pointer, a list pointer and a state pointer.
On a nonempty cell it links the head and state to the environment, runs
the body, then links the tail and new state. The tail address decreases.
The abstract charge is five ticks beyond the body per element and one at
the end. A counted loop computes its length and initial state once and
pays three ticks in addition to the body per iteration, plus two for
control at entry. Its index is a short word. Induction on instructions,
and on the remaining iterations for scans and loops, gives the following
simulation. On a well-formed store containing its input, a valid abstract run
with budget \(T\) preserves the old cells, represents its specified output at the returned pointer and takes
at most \(T\) ticks after loading. The new cells are bounded by \(T\)
as well. The interpreter receives neither the budget nor a trajectory.

\step{Interpreting a tick}
Use a fixed array for tags and one for each possible payload field.
The allocation counter selects the next fresh address, and a pointer
selects a previously allocated address. Each access to one array costs a RAM step. Each link, tag test, scalar gate or pointer
projection takes a bounded number of ordinary operations. Compile the
fixed finite control tree into jumps, using the current state and index
as loop registers. The depth of nesting is fixed by the program.
Loading input or constructing bit lists recursively uses an explicit
stack with constant work per cell. Flattening the raw input into tags
and fields also costs linear time. Thus one fixed
constant times the total charge suffices for the RAM simulation.
The store's mathematical lookup function denotes an array read.
The time counter is for the proof and never controls a branch.
The only numeric literals in the gate language are fixed naturals.
There is no operation for selecting an arbitrary real or solving a
subproblem from a certificate.

\step{Lists and tables}
Sorting begins with singleton runs and merges neighboring runs in
passes. Each pass consumes and writes a linear number of list cells.
A logarithmic number suffices. Binary tries of logarithmic depth
implement indexed tables, including ranked access in a sorted list.
Even binary search using one such access at each step costs only a
squared logarithm. Creating, filtering, reversing and joining the lists
in the counting operations charges every scanned and produced record.

\newpage
\subsection{Budgets, coin reads and actual outputs}
\markright{Real RAM bounds}
The program constructors in Lean supply finite instruction trees with
a fixed integer constant \(k\) and prove a run on each input.
For an analysis volume \(V\) the intermediate time and word-magnitude
bounds have the respective forms
\begin{equation}\label{eq:budget}
 (V+1)\,2^{(\lfloor\sqrt H\rfloor+1)k},
 \qquad 2^{(H+1)k}.
\end{equation}
A fixed product of the overhead factors adds their exponents. A batch
of \(O(V+1)\) records with local work bounded by one overhead factor
fits the time bound by summing that work. The same holds through a
fixed number of nested logarithmic loops, since \(H+1\) is bounded
by a fixed power of \(2^{\lfloor\sqrt H\rfloor+1}\).
A product call with polynomial-sized names can take \(u=O(H+1)\)
in Lemma~P. For \(q\le 2^{O(H+1)}\), its factor \(S(q)^5(u+1)^2\)
also fits. The volume is a proof parameter, unavailable to the program.

For the deterministic core take \(V=2^{10k_0}\). For the randomized
three-list core the volume is
\((2^{9k_0}+1)(1+\bar J)\), including the allowance for early returns
in Section~\ref{sec:random}.
This is polynomial on every path and its mean is at most
\(2(2^{9k_0}+1)\). For a single list the random volume adds the split volumes to
\(2^{9k_0}\). The split count fits in the overhead. Thus even the largest costs
and the allocation counter have \(O(\log(n+2))\) bits on every path.

\step{Fair bits}
The Real RAM header computes \(H\) and \(R_0=64H\) from \(n\). Its own execution
uses at most \(101+60n\) ticks. A cursor starts at zero. Each toss
reads the next bit, increments the cursor and writes a Boolean cell.
Link \(H\) such cells into a list and link \(R_0\) lists into the tape.
There are
\[
  D_0=64H^2\ \text{draws},\quad
  1+(2+2H)R_0\ \text{tape cells},\quad
  (4H+4)R_0+1\ \text{additional ticks}
\]
for draws and control beyond the cell charges. Indeed the empty list
uses one cell and one additional tick. A cons adds one link cell and
three control ticks, and the bit itself uses one cell and one draw tick.
Splitting a string into equal chunks and reading each chunk as a word
with its first bit least significant are bijections. Hence fair independent
bits give precisely the uniform words of Section~\ref{sec:random}.

\step{Same execution}
Read the returned list by following its tail pointers. Each answer has
a flag and two indices. The charge is \(16s+1\) ticks for \(s\) answers.
Let \(T(\omega)\) include header, loading, generation, execution and this
readout. Write \(T_{\rm det}\) for the deterministic cost including
input and readout. Two streams with the same \(D_0\)-bit prefix yield the same
store, output, draw count and cost. Write \(T(z)\) for that cost on
prefix \(z\). For fixed constants \(b,w\) chosen before the input,
the formal bounds, separately for each applicable program, are
\begin{align}
 \left(\sum_{z\in\{0,1\}^{D_0}}T(z)\right)^2
   &\le (2^{D_0})^2(n+1)^3 S(n)^b, \label{eq:expect}\\
 T_{\rm det}^3&\le(n+1)^5 S(n)^b .\label{eq:det}
\end{align}

On every path the cost, short magnitudes and allocation count are bounded by
\(2^{(\bits(n)+1)w}\), with a separate sign if needed. No such bound is
placed on real magnitudes. The sums and powers in~\eqref{eq:expect} and
\eqref{eq:det} occur only in proofs. Each prefix has probability
\(2^{-D_0}\). Dividing~\eqref{eq:expect} by \(2^{2D_0}\) and taking a
square root bounds \(\EE T\) by \((n+1)^{3/2}S(n)^{b/2}\).
A cube root in~\eqref{eq:det} gives \((n+1)^{5/3}S(n)^{b/3}\).
These yield the stated Real RAM time bounds, since
\(S(n)=\exp(O(\sqrt{\log n}))\). Space for input, stack, store and output is at most linear in the charged work.

\section*{Evidence and scope}\markright{Evidence and references}
\phantomsection\addcontentsline{toc}{section}{Evidence and scope}
The Lean entry file checks these \texttt{RealT4} declarations and their
axioms. The bounds concern the same programs that return the witnesses.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Claim & Declaration & Guarantee\\
\midrule
R & \texttt{real\_three\_sum\_las\_vegas} & Three lists, \eqref{eq:expect}\\
D & \texttt{real\_three\_sum\_deterministic} & Three lists, \eqref{eq:det}\\
S & \texttt{real\_three\_sum\_single\_las\_vegas} & Distinct indices, \eqref{eq:expect}\\
S & \texttt{real\_three\_sum\_single\_deterministic} & Distinct indices, \eqref{eq:det}\\
P & \texttt{AP.physical} & Product and store, \eqref{eq:product}\\
\bottomrule
\end{tabular*}
\end{center}
The two pointwise output equivalences are \texttt{target\_iff} and
\texttt{distinct\_iff}. The finite bit accounting includes the cursor,
writes and output.
The interpretation of independent fair bits, the constant-factor RAM
implementation of ticks and the final asymptotic conversions above are
mathematical arguments in the paper. The verification record specifies
the pinned dependencies, checks and remaining trust assumptions.

\step{Disclosure}
This is an AI research candidate. OpenAI models working through Codex
developed the arguments, wrote the manuscript and Lean proofs, and checked
the work. Separate AI reviewers can share blind spots. No human proof
review is claimed. LamKappa serves solely as release maintainer.
No human mathematical authorship, institutional endorsement, peer review
or priority is claimed.

\step{Reuse}
The original text, figures and \LaTeX{} source are offered under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} and the
original Lean code and configuration under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}, to the
extent applicable rights are held. Third-party terms are separate.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection

\endgroup

\end{document}